\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{The Principal Taylor Radius of a Scalar Two-Logarithm Memory Inverse}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ \small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\quad ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the exact Taylor convergence radius of the principal inverse of a fixed scalar two-logarithm memory kernel. The nearest accessible conjugate folds occur at modulus between
$0.50184467167628306813$ and $0.50184467167628306847$.
The proof combines a certified critical-point enclosure with a boundary inequality on a rectangle whose right edge contains the actual critical points. Rouch\'e's theorem constructs a unique simple inverse on the entire disk, and a horizontal interior approach establishes that the folds are singularities of that germ. Two finite directed-interval computations are provided. The result concerns the stipulated scalar analytic model, not a constitutive or multicomponent hydrodynamic theory.
\end{abstract}

\section{Principal inverse and statement}

Consider a dimensionless scalar spectral equation
\begin{equation}
 F(s,Q)=s-QK(s)=0,\qquad K(s)=-\frac{L(s)}{2s},
 \quad L(s)=\log(1-c_+s)+\log(1-c_-s),
 \label{eq:model}
\end{equation}
where $c_\pm=1\pm i/2$. Both logarithms are germs equal to zero at the origin. This is the stipulated uniform-density two-logarithm model ($m=0$, splitting parameter $a=1/2$); we make no microscopic realization assumption. For example, $K$ is also the germ of the weighted average
\[
 \frac12\sum_{\pm}c_\pm\int_0^1\frac{dx}{1-c_\pm sx}.
\]
In particular $L=-2s+O(s^2)$, so the removal $K(0)=1$ is analytic. The implicit function theorem at $(s,Q)=(0,0)$ gives the unique principal germ $s(0)=0$. Let $R_Q$ be its Taylor radius. Wherever the quotient is defined put
\begin{equation}
 q(s)=s/K(s)=-2s^2/L(s),\qquad H(s)=2L(s)-sL'(s).
 \label{eq:q}
\end{equation}
The apparent singularity of $q$ at zero is removable, with $q'(0)=1$.

A critical point of $q$ is a possible branch singularity but need not belong to the principal inverse. Furthermore a local critical-point enclosure alone says nothing about whether the principal inverse has a nearer singularity. We prove both the lower bound for the entire disk and accessibility at its boundary.

\begin{theorem}
Set
\[
 z=0.62188630077865736895+0.37222287551944142312i,
 \qquad r=10^{-20}.
\]
There is exactly one zero $s_c$ of $H$ in $|s-z|<r$, counting multiplicities, with the logarithms continued as in \eqref{eq:model} through the right half-planes of their arguments. Set $Q_c=q(s_c)$. Then
\begin{equation}
 R_Q=|Q_c|,\quad
 0.50184467167628306813<R_Q<0.50184467167628306847.
 \label{eq:radius}
\end{equation}
The distinct points $Q_c,\overline{Q_c}$ are simple square-root folds accessible from the principal germ. For $Q=D_0\tau_* k^2$, with $D_0\tau_*>0$ fixed, the corresponding Taylor radius in $k$ equals $\sqrt{R_Q/(D_0\tau_*)}$.
\end{theorem}

\section{Exact derivatives and local enclosure}

In any region where the real parts of the two logarithm arguments are positive, take the single-valued right-half-plane logarithms, matching the germs wherever connected to zero. Direct differentiation gives, for $j\ge1$,
\begin{equation}
 L^{(j)}=-(j-1)!\sum_{\pm}
       \left(\frac{c_\pm}{1-c_\pm s}\right)^j,
 \quad H'=L'-sL'',\quad H''=-sL'''.
 \label{eq:deriv}
\end{equation}
At points where $L\ne0$,
\begin{equation}
 q'=-\frac{2sH}{L^2},\qquad
 q''=-\frac{2(H+sH')}{L^2}+\frac{4sHL'}{L^3}.
 \label{eq:qderiv}
\end{equation}
An independent expression for the derivatives uses the product
\[
 P(s)=(1-c_+s)(1-c_-s)=1-2s+\tfrac54s^2.
\]
Then
\begin{equation}
 L'=P'/P,\quad L''=P''/P-(P'/P)^2,\quad
 L'''=2(P'/P)^3-3P''P'/P^2.
 \label{eq:alternate}
\end{equation}
This does not replace the branch-defined sum of logs by a potentially ambiguous logarithm of the product.

Write
\[
 Z=[\Re z-r,\Re z+r]+i[\Im z-r,\Im z+r].
\]
It contains the disk and has both logarithm arguments in the open right half-plane. On $|s-z|=r$, Taylor's integral remainder implies
\[
 |H(s)-H'(z)(s-z)|\le
 |H(z)|+\tfrac12 r^2\sup_{v\in Z}|H''(v)|.
\]
The directed-interval certificate described in Section~\ref{sec:cert} gives the strict bounds
\begin{equation}
 |H(z)|+\tfrac12r^2\sup_Z|H''|<6.178\,10^{-20}
 <1.550\,10^{-19}<r|H'(z)|.
 \label{eq:roucheroot}
\end{equation}
Rouch\'e's theorem against $H'(z)(s-z)$ yields one zero counted with multiplicity, hence it is simple. The same box encloses $q(s_c)$, excludes $L(s_c)=0$ and $s_c=0$, and gives exactly the radius bounds on $|Q_c|$ in \eqref{eq:radius}. For orientation, the complex value is approximately
\[
 Q_c\simeq0.4464187800986204135+0.229256073562154379i;
\]
its imaginary part is certified positive. Equation \eqref{eq:qderiv} now gives $q'(s_c)=0$ and $q''(s_c)=-2s_cH'(s_c)/L(s_c)^2\ne0$.

\section{A rectangle containing the entire principal branch}
\label{sec:global}

Write $x_c=\Re s_c$ and $y_c=\Im s_c$. Use the true, not rounded, rectangle
\begin{equation}
 \mathcal D=\{s:-4/5<\Re s<x_c,\; |\Im s|<3/5\}.
 \label{eq:D}
\end{equation}
Since
\[
 \Re(1-c_\pm s)=1-\Re s\pm\tfrac12\Im s
 \ge1-x_c-3/10>0
\]
on its closure, $L,K$ are holomorphic on a neighborhood of that closure, with the removal at zero understood. If $L=0$ there, then $P=1$, hence $s=0$ or $s=8/5$. Only zero belongs to the rectangle. In particular $q$ is analytic on a neighborhood of its boundary; conjugation swaps the log factors and gives $q(\overline{s})=\overline{q(s)}$.

The following two boundary assertions are finite interval certificates; their exact verification procedure is given in Section~\ref{sec:cert}.
\begin{enumerate}
\item On the left edge, the top and bottom, and the right edge outside the intervals $y\in[0.370,0.375]$ and $y\in[-0.375,-0.370]$,
\begin{equation}
 2|s|^2>|Q_c||L(s)|.
 \label{eq:strict}
\end{equation}
\item On the remaining upper right segment let $\phi(y)=|q(x_c+iy)|^2$. Its second derivative is
\begin{equation}
 \phi''(y)=2|q'(x_c+iy)|^2-
  2\Re\!\left(q''(x_c+iy)\overline{q(x_c+iy)}\right)>0.3138
 \label{eq:vertical}
\end{equation}
uniformly for $y\in[0.370,0.375]$.
\end{enumerate}
Since $y_c$ is strictly inside the latter segment and $q'(s_c)=0$, $\phi'(y_c)=0$. Strict convexity yields $\phi(y)\ge\phi(y_c)=|Q_c|^2$ with equality only at $y_c$. Conjugation supplies the identical conclusion on the lower segment. Combining both tests, every boundary point satisfies
\begin{equation}
 |Q_cK(s)|\le |s|,
 \label{eq:edge}
\end{equation}
with equality precisely at $s_c$ and $\overline{s_c}$.

For each $|Q|<|Q_c|$, equation \eqref{eq:edge} implies $|QK(s)|<|s|$ on the whole boundary (which excludes zero). By Rouch\'e, $F(\cdot,Q)$ has exactly one interior zero counting multiplicities, because $s$ has exactly one. The zero is simple for every such $Q$. Implicit-function neighborhoods give local holomorphic solutions; uniqueness within the fixed rectangle makes them agree on overlaps. The resulting holomorphic function on the entire disk has $s(0)=0$, so it is the actual principal germ. This proves $R_Q\ge|Q_c|$ without assumptions about any other sheet or critical value.

\section{Accessibility and the fold}

At $s_c$, $q'=0$ implies the first directional derivatives of $|q|^2$ vanish. Its horizontal second derivative there is
\[
 2\Re(q''(s_c)\overline{q(s_c)})=-\phi''(y_c)<0.
\]
Hence for all sufficiently small positive real $h$,
\[
 s_h=s_c-h\in\mathcal D,\qquad
 |q(s_h)|<|Q_c|,\qquad q(s_h)\longrightarrow Q_c.
\]
Since $F(s_h,q(s_h))=0$, uniqueness in $\mathcal D$ proves that the principal inverse at $q(s_h)$ is exactly $s_h$. Thus it approaches $s_c$ along actual interior disk points. If it were holomorphic at $Q_c$, continuity would give $s(Q_c)=s_c$; the local analytic identity $q(s(Q))=Q$ would differentiate to $q'(s_c)s'(Q_c)=1$, a contradiction. This proves the reverse radius inequality, and conjugation establishes the other accessible singularity.

Since $q''(s_c)\ne0$, the exact local analytic factorization is $q(s)-Q_c=(s-s_c)^2 b(s)$ with $b(s_c)\ne0$. An analytic square root of $b$ converts this to a locally invertible coordinate squared. The two local branches consequently have simple square-root behavior; the approach above places the principal one in this fold. The $k$-radius follows by composition with $Q=D_0\tau_*k^2$ and the nonzero derivative of this map at each preimage of $Q_c$. No exclusion of other equal-modulus singularities is needed.

\section{Finite directed-interval certificate}
\label{sec:cert}

The accompanying two executable Python 3 scripts are the complete numerical checks. They use mpmath 1.3.0 directed interval arithmetic at 50 and 60 decimal digits, respectively. This is a computer-assisted proof conditional on correct interval operations, not a formal proof-assistant certificate. The scripts contain no floating-point root search: $z$, $r$, and all interval subdivision endpoints are exact decimal rationals. Rational endpoints are converted by outward interval division. For positive-real-part complex arguments $w$ the evaluated logarithm is $\log|w|+i\operatorname{atan2}(\Im w,\Re w)$; both log arguments stay in that half-plane. Formula \eqref{eq:deriv} is used by the first script and the different rational derivative formula \eqref{eq:alternate} by the second.

For \eqref{eq:roucheroot}, the first replay yields the outward strict bounds in that equation; for example the Taylor comparison upper endpoint is below $6.1775800\,10^{-20}$ and the linear lower endpoint exceeds $1.5503012\,10^{-19}$. Both enclose $|q(Z)|$ strictly inside the exact decimal bounds in \eqref{eq:radius}, with the second explicitly asserting both inequalities against rational endpoints. The second also explicitly excludes zero denominators and establishes $\Im Q_c>0$.

For \eqref{eq:strict}, define $x_\pm=\Re z\pm r$ and the exact upper radius bound\[ M=0.50184467167628306847. \] By reflection it suffices to cover the upper half. The left edge is $x=-4/5$, $0\le y\le3/5$; the top is $y=3/5$, $-4/5\le x\le x_+$ (an intentional extension beyond $x_c$); the two right segments are in $x\in[x_-,x_+]$, with $y$ as in Table~\ref{tab:cover}. The first script checks a lower endpoint of $2|s|^2$ divided by an upper endpoint of $|L|$ against the certified upper radius. The second instead checks the nondivided $2|s|^2>M|L|$. On failure to certify a box, bisect the varying coordinate at its exact rational midpoint and test both closed children. The two children cover the parent. No failed terminal leaf remains, and the actual cover counts match under the two distinct tests.

\begin{table}[ht]
\centering
\caption{Exact rational interval covers (both replays).}
\label{tab:cover}
\begin{tabular}{lrr}
\toprule
Segment & Certified leaves & Maximum depth\\
\midrule
Left, $0\le y\le3/5$ &1&0\\
Top, $-4/5\le x\le x_+$ &10&4\\
Right, $0\le y\le0.370$ &504&16\\
Right, $0.375\le y\le0.6$ &394&15\\
\bottomrule
\end{tabular}
\end{table}

For \eqref{eq:vertical}, the first script directly bounds the second derivative in one box $x\in[x_-,x_+]$, $y\in[0.370,0.375]$, yielding a lower endpoint above $0.3138355656670$. The alternate derivative calculation subdivides the $y$-interval into 100 equal rational closed pieces, yielding a uniform lower endpoint above $3.2531290366514$. Since these are bounds over whole boxes including the unknown actual $x_c$, not samples at rounded critical coordinates, the convexity argument remains valid at the exact fold. Both scripts and their SHA-256 manifest (\texttt{anc/SHA256SUMS.log}) are included with the source.

\section{Comparison and scope}

Amoretti, Anselmi and Brattan \cite[Secs.~3.5--3.6]{AAB} study the uniform nondispersive single-log spectral equation. In their variables $u=1-i\omega\tau_*$ and $q=c k^2\tau_*^2$, Eqs.~(78)--(91) give $q=-(1-u)^2/\log u$. Its real stationarity equation away from the removable origin is $2u\log u=u-1$, with nontrivial real root about $0.2846681$; the dimensionless critical momentum is about $0.6381727$. They establish the local fold and explicitly leave the global exclusion of closer complex singularities as a further step. Our fixed two-log extension is not a derivation from their theory. Here a different rectangle construction resolves the global principal-germ question for the stipulated extension.

In the single-log scalar model, there is also a simple reason the real fold controls the principal radius. Write $K_0(s)=-\log(1-s)/s=\sum_{n\ge0}s^n/(n+1)$ for $|s|<1$. Let $t_*$ be the first positive critical point of $t/K_0(t)$: it exists because the ratio starts with derivative one and tends to zero as $t\uparrow1$. The derivative equation above has just one interior critical point, since $g(u)=2u\log u-u+1$ is strictly convex, $g(0+)=1$, $g(1)=0$, and $g(e^{-1/2})<0$. On $|s|=t_*$, positivity of the coefficients gives $|K_0(s)|\le K_0(t_*)$. Rouch\'e then constructs the whole principal disk of radius $t_*/K_0(t_*)$. The positive real branch approaches $t_*$ from below; the identity derivative fails at the fold, proving equality. Such a coefficient bound does not directly establish our two-log value.

A density convention matters when comparing beyond the uniform case. For a normalized weight $(m+1)x^m$ on $[0,1]$, the $m=2$ single-log kernel is
\[
 K_2(s)=3\int_0^1\frac{x^2}{1-sx}\,dx
       =-3\frac{\log(1-s)+s+s^2/2}{s^3}.
\]
Its endpoint is divergent, since at $s=1$ the integral dominates
$\frac34\int_{1/2}^1dx/(1-x)$.
By contrast the primary power-law density in Eq.~(98) of \cite{AAB} is proportional to $(\tau_*-\tau)^m$, which after normalization gives $(m+1)(1-x)^m$. Its endpoint integral is $(m+1)/m$ for $m>0$, and equals $3/2$ at $m=2$. The two conventions coincide at $m=0$ only in this comparison. No finite-endpoint substitution for the first density is valid; none is used in the theorem.

The result is restricted to the scalar analytic kernel \eqref{eq:model} at $m=0$ and $a=1/2$. No conclusion is asserted for other splitting parameters, nonuniform densities, matrix-coupled modes, physical magnetic-field dependence, QCD, constitutive effective theory realizability, or unrestricted inverse sheets. The proof concerns the Taylor germ itself and makes no claim of uniqueness of all singularities on its convergence circle.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation. Human checking and understanding cover some, but not all, parts of the work; comprehensive human verification is not claimed.

\end{document}